\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{xcolor,microtype,amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={Counting revealing records with conditional Kolmogorov complexity},pdfauthor={Saman Farhat}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\TV}{\operatorname{TV}}\newcommand{\U}{\mathsf U}
\newcommand{\SZK}{\mathsf{SZK}}
\newcommand{\dd}{\mathsf d}
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Counting revealing records with conditional Kolmogorov complexity}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Counting revealing records with conditional Kolmogorov complexity},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Counting revealing records with conditional Kolmogorov complexity}{Saman Farhat}

\begin{abstract}
Two readers receive different subsets of \(q\) numbered records about a uniform string, one record for each block of \(L\) bits. Each bit selects one of two known sampling laws for a fresh observation. A revealing record permits decoding of its block with error at most \(L2^{-2L}/2\). Every other record gained or lost is within \(L2^{-2L}/2\) in total variation of independence from its block. Shared records may reveal partial information. The plain conditional Kolmogorov complexity of the string is the length of a shortest program printing it given a reader's records. Rounding the saving to the nearest block estimates the net gain in revealing records. For simultaneous correctness over all subsets on one draw, the worst-case threshold at fixed confidence is \(2q+O(1)\) bits per block. Testing each record against the empty set and summing the labels lowers this threshold to \(2\log_2 q+O(1)\). For direct comparisons restricted to the empty set and all size-\(k\) subsets, the threshold is \(2\log_2\binom qk+O(1)\), uniformly in \(1\le k<q\).
\end{abstract}
\section{What the reader learns from the list}

A reader receives envelopes \(1,3,6,7\) out of eight numbered envelopes. Before opening any of them, the reader can write
\[
                         1\,0\,1\,0\,0\,1\,1\,0 .
\]
There is a one in each position whose envelope arrived. If a string begins with these eight bits, a program describing it to this reader can omit the prefix. The reader can supply it from the list of envelope numbers.

For a list fixed in advance, the chance that it spells a uniform eight-bit prefix is one in 256. Now draw the string once and consider \emph{every} list. Whatever the prefix turns out to be, one reader can supply it.

This coincidence can also make a useful envelope look less useful. Suppose envelope 8 contains a copy of the last eight bits of the string. The other seven are empty. How many bits does a reader save on receiving envelope 8? For one reader the list of empty envelopes already spells the first seven of those eight bits. That reader could have omitted them anyway.

Divide a uniform string into \(q\) independent blocks of \(L\) bits, with one numbered record per block. Now put an observation in the record for each bit. A zero calls the first of two known sampling circuits and a one calls the second. Each call uses fresh random bits. A \emph{revealing} record lets the reader recover its block with small error. At the other extreme, a record is nearly independent of its block. Section~\ref{sec:model} gives the precise guarantees. A record with neither guarantee may be shared by two readers, but it may not change hands.

Give each reader a shortest program for printing the string with that reader's records as input. Its length is the \emph{plain conditional Kolmogorov complexity} of the string. If the second reader gains two revealing records and gives up one, we expect a saving of one block. How long must a block be for the nearest whole number of blocks saved to give the right net count on every allowed comparison?

\paragraph{The thresholds.}
Even lists of the same size can spell a substantial prefix. Number the 28 pairs of envelopes in our example lexicographically from zero. Pair number ten, \(\{2,6\}\), spells \(1010\) in four bits. The first sixteen pairs suffice to spell every four-bit prefix.

With \(N\) allowed lists, the error in the predicted saving is at most \(\lceil\log_2 N\rceil\) bits plus a confidence allowance and a constant, apart from the small probability of error due to sampling (Theorem~\ref{thm:window}). The difficulty is that a shared record may reveal part of a block. In a modified experiment that makes the two extreme cases exact, we order the possible strings by their probability given each reader's records. We count through the last string tied with the one drawn. Each additional independent fair bit doubles this count. The factor from the partly revealed blocks cancels when we subtract the logarithms.

Rounding tolerates an error strictly smaller than half a block. This accounts for the factor of two in Theorem~\ref{thm:cardinality}. At fixed confidence, the worst-case threshold is \(2q+O(1)\) bits per block for all subsets and \(2\log_2\binom qk+O(1)\) for the empty list together with all lists of size \(k\), uniformly in \(1\le k<q\). The matching lower bounds use only the numbers on the envelopes.

For the count alone, compare each record with the empty list. Give it a one if it saves more than half a block and a zero otherwise. Add the labels of records gained and subtract those of records lost. Only \(q+1\) lists enter the tests, so the threshold falls to \(2\log_2 q+O(1)\). The empty list matters. As envelope 8 suggests, two readers who differ by just one record can still get a direct comparison wrong (Theorem~\ref{th:scale}).

\paragraph{Relation to earlier work.}
For a fixed number of random variables one can list the entropy, or average uncertainty in bits, of each nonempty subcollection. For a tuple of strings one can similarly list their Kolmogorov complexities by subcollection. Kaced shows that the two kinds of lists have the same attainable limits after normalization \cite[Theorems~3.2--3.3, extended version]{kaced}. Here the number of records may grow, and we need an error in bits for one realized target before dividing by \(L\).

Our sampling experiment comes from statistical zero knowledge. In such a proof an efficient simulator can reproduce, to within a small statistical error, what the verifier sees on a true assertion. Sahai and Vadhan showed how to transform two sampling circuits so that close output laws become nearly identical and far ones nearly disjoint \cite[Lemma~3.3]{sv}. Vadhan used a fair bit to select the circuit and related the uncertainty left about that bit to the distance between the laws \cite[proof of Proposition~3.2]{vadhan}. Each bit of our target plays this role.

Allender, Hirahara and Tirumala ask which decision problems can be expressed by randomized tests of whether individual strings have high or low Kolmogorov complexity \cite[Theorems~15, 28 and~29, conference version]{aht}. They require the sets of YES and NO inputs to be separately decidable. Each query has length at least a fixed positive power of the input length, and the error for a definite answer eventually falls below every inverse polynomial. One query characterizes noninteractive statistical zero knowledge, where the prover sends one message using a shared random string. Boolean formulas of queries characterize the interactive class. Circuits, which may reuse gate outputs, characterize the problems reducible to that class by deterministic polynomial-time truth-table reductions, which prepare all queries in advance.

In Section~\ref{sec:decision} we vary the records given to a program for one uniform target. Under the same decidability restriction, one comparison with a prescribed margin and high confidence characterizes the interactive class. Circuits of comparisons give the same truth-table closure. Section~\ref{sec:width} asks how short each record can be if withholding any one leaves the target uniform. The number of bits the program supplies determines the required width up to a constant.

\section{One string and its records}\label{sec:model}

Fix an optimal computer for plain binary programs. The \emph{plain conditional Kolmogorov complexity} \(C(b\mid v)\) is the length in bits of a shortest program printing \(b\) with auxiliary input \(v\). We write \(C(b)\) when the auxiliary input is empty. The computer knows where the program ends and has no time bound. Optimality means that it can simulate each fixed computable decoding rule at a constant cost in program length. We fix a tuple encoding with length fields for variable-length entries and polynomial-time encoding and decoding. All logarithms have base two.

\paragraph{The source of a record.}
A \emph{sampling circuit} takes a fixed number of independent fair bits and returns a binary string of fixed length. We measure how well an observation distinguishes two output laws \(P,Q\) on the same finite space by their \emph{total variation distance}
\[
  \TV(P,Q)=\tfrac12\sum_y|P(y)-Q(y)|=\max_E |P(E)-Q(E)|,
\]
where \(E\) ranges over sets of outputs. In particular, changing the law from \(P\) to \(Q\) changes the probability of any event by at most this distance.

The input consists of \(q\ge1\) pairs of sampling circuits. The two circuits in each \emph{source pair} have the same output length. Call a pair \emph{close} if the distance between its output laws is at most \(1/3\), \emph{far} if it is at least \(2/3\), and \emph{intermediate} otherwise. A pair that is close or far is \emph{promised}. These terms always refer to the original circuits.

We first transform the circuits so that close laws become nearly identical and far laws nearly disjoint. Fix integers \(L\ge1\), the number of bits in a block, and \(p\ge2\), the \emph{polarization exponent}. The polarization lemma of Sahai and Vadhan \cite[Lemma~3.3]{sv} gives a polynomial-time transformation with \(p\) supplied in unary. Write \(P_{i0},P_{i1}\) for the transformed laws at index \(i\) and put \(\Delta_i=\TV(P_{i0},P_{i1})\). Then
\[
 \text{close source}\ \Longrightarrow\ \Delta_i\le 2^{-p},
 \qquad
 \text{far source}\ \Longrightarrow\ \Delta_i\ge1-2^{-p}.
\]
The strict cutoffs in the lemma give the same source classes here. Every probability from a finite tape of fair bits is a fraction with denominator a power of two, as is the distance. It cannot equal \(1/3\) or \(2/3\). Unless we specify a construction, we use only the two displayed guarantees.

\paragraph{One draw for all readers.}
Choose independent uniform \(L\)-bit blocks \(B_1,\ldots,B_q\). Their concatenation \(B=B_1\cdots B_q\) is the \emph{target}, of length \(M=qL\). For each bit of \(B_i\), use its value \(a\) as a label and draw one observation from \(P_{ia}\), using fresh random bits each time. This rule for sampling from a label is a \emph{channel}. Record \(T_i\) contains the two transformed circuit descriptions and the \(L\) observations in order. A program can therefore compute the laws exactly by running the circuits on every possible random tape.

Write \([q]=\{1,\ldots,q\}\). A reader who receives the records indexed by \(A\subseteq[q]\) has \emph{view}
\[
 V_A=\langle q,L,A,(T_i)_{i\in A}\rangle ,
\]
with records in increasing order. We call \(A\) the \emph{name} of the view. Even \(V_\varnothing\) supplies \(q,L\). Two readers who see record \(i\) see the very same \(T_i\).

For a far source we can recover the label by choosing the more likely of the two circuits. For a close source we can replace the observation by one independent of the label, with the same marginal law. The error probability in the first case and the total variation cost in the second are each at most \(2^{-p}/2\) per bit, as we show in Section~\ref{sec:threshold}. We write \(\varepsilon=L2^{-p}/2\) for the corresponding allowance per block.

\paragraph{What counts as success.}
We count a record as revealing precisely when its source is far. Let \(f(J)\) count these records in \(J\subseteq[q]\). Passing from \(A\) to \(D\) saves \(\dd(A,D)\) bits and gives a net gain of \(h(A,D)\) revealing records, where
\[
 \dd(A,D)=C(B\mid V_A)-C(B\mid V_D),\qquad
 h(A,D)=f(D\setminus A)-f(A\setminus D).
\]
The ordered pair \((A,D)\) is \emph{admissible} if every index belonging to exactly one of the sets is promised. For instance, a comparison of \(\{1,2\}\) with \(\{2,3\}\) requires promises at \(1\) and \(3\) alone. Record \(2\) may reveal part of its block.

The \emph{direct estimate} rounds \(\dd(A,D)/L\) to the nearest integer, with a fixed rule for ties. Sampling takes polynomial time when \(L,p\) are polynomially bounded in the input length. The estimate uses shortest program lengths, which in general are uncomputable.

A \emph{catalogue} \(\mathcal F\) is a nonempty family of names fixed before the draw. An estimate succeeds if it equals \(h(A,D)\) for every admissible ordered pair in \(\mathcal F\) on that draw. Fix \(0<\delta<1\). A \emph{worst-case threshold} of \(a+O_\delta(1)\) at confidence \(1-\delta\) means that there are constants \(c_\delta,q_\delta\) such that for \(q\ge q_\delta\) both of the following hold.
\begin{itemize}
\item At every integer \(L\ge a+c_\delta\), every source list succeeds with probability at least \(1-\delta\).
\item At each integer \(1\le L\le a-c_\delta\), some source list succeeds with probability less than \(1-\delta\).
\end{itemize}
The constants may depend on the description conventions. A threshold uniform in \(k\) uses the same constants for every indicated value of \(k\).

\section{How many bits can a record name save?}\label{sec:threshold}

With \(N\) names we may have to make \(N^2\) comparisons. We will bound the error once for each name. The point is to find a quantity close to each description length whose \emph{difference} between two views is exactly the number of bits we expect to save.

\begin{theorem}[Simultaneous comparison]\label{thm:window}
Take \(p=2L\). For every source list, every catalogue \(\mathcal F\) of \(N\ge1\) names, and every integer \(s\ge1\), with probability at least \(1-2^{-s}-q\varepsilon\),
\begin{equation}\label{eq:window}
 \bigl|\dd(A,D)-Lh(A,D)\bigr|\le \lceil\log N\rceil+s+c
\end{equation}
for every admissible \((A,D)\) in \(\mathcal F\). The constant \(c\) depends only on the fixed description conventions.
\end{theorem}

Suppose the two readers share a record that rules out some values of its block and makes others unlikely. Counting the bits still uniform in each view leaves out the cost of describing this block. We keep that cost in both descriptions. To see how it cancels, first consider how a list of possible targets changes when we append independent fair bits.

\subsection{Description length and probability rank}

Fix a view value \(v\). Write \(P_v\) for the \emph{posterior}, the conditional law of the target given that view. List the targets in decreasing order of probability. For a target \(b\) with \(P_v(b)>0\), count through the end of its group of ties. We call this count its \emph{end rank}
\[
 E_v(b)=\#\{z:P_v(z)\ge P_v(b)\}.
\]
For probabilities \((4,2,2,1)/9\), the two middle outcomes occupy positions 2 and 3. Both have end rank 3. Append two independent fair bits to each outcome. The four copies of the first outcome now occupy positions 1 through 4, and the eight copies of the middle outcomes occupy positions 5 through 12. Each of the latter has end rank \(12=4\cdot3\), whichever way we order the ties.

Assigning the shortest available binary strings in decreasing order of probability gives an optimal one-to-one code, in which distinct outcomes have distinct descriptions \cite[p.~778, after (8)]{kv}. The count \(E_v(b)\) occurs in the upper bound for coding with side information in Gavalakis and Kontoyiannis \cite[Theorem~3.3, (8), extended version]{gk}. We need an upper bound on plain complexity and a bound on how often a program can beat the logarithm of this count.

\begin{lemma}[Description length at a fixed view]\label{lem:tier}
Suppose one algorithm computes from \(v\) the finite domain and rational probabilities of \(P_v\). There is a constant \(c_0\), uniform in \(v\), such that for \(B\) of law \(P_v\) and every integer \(t\ge1\),
\[
 C(b\mid v)\le \log E_v(b)+c_0\quad(P_v(b)>0),\qquad
 \Pr\{C(B\mid v)<\log E_v(B)-t\}\le 2^{1-t}.
\]
Appending \(j\ge0\) independent fair bits multiplies each supported end rank by \(2^j\). Inserting fixed bits at known positions preserves it.
\end{lemma}
\begin{proof}
Break ties lexicographically. To name entry \(j\ge1\), write \(j\) in binary and omit its leading one. A fixed interpreter restores the one, computes the list from \(v\), and prints entry \(j\). For the entry \(b\) this uses \(\lfloor\log j\rfloor\le\log E_v(b)\) bits besides the interpreter.

Call \(b\) bad if \(C(b\mid v)<\log E_v(b)-t\). Stop the list at the end of any group of ties, say at position \(r\). Every bad entry so far has a program shorter than \(\log r-t\). There are at most \(2^{1-t}r\) such programs, and none if the cutoff is nonpositive.

To pass from a count to a probability, let \(w_1>\cdots>w_e>0\) be the distinct positive masses and \(r_j\) the last position of the group with mass \(w_j\). Put \(w_{e+1}=0\). Give each entry in the first \(r_j\) positions weight \(w_j-w_{j+1}\), for each \(j\). An entry in group \(i\) then receives total weight
\(\sum_{j=i}^e(w_j-w_{j+1})=w_i\).
Thus the bad entries have total probability at most
\[
 2^{1-t}\sum_{j=1}^e(w_j-w_{j+1})r_j=2^{1-t}.
\]
Finally, appending \(j\) independent fair bits replaces each outcome by \(2^j\) copies and divides its mass by \(2^j\). All groups keep their order. Inserting fixed bits gives each outcome just one copy of the same mass.
\end{proof}

\subsection{Why the common records cancel}

\begin{proof}[Proof of Theorem~\ref{thm:window}]
We change the law of the draw to make the two extreme cases exact. The reader must still be able to compute the posterior from the transformed circuits alone, without knowing which sources were promised.

\emph{Changing the observations.}
Put \(\rho=2^{-2L}\). Call a transformed channel \emph{low} if \(\Delta_i\le\rho\), \emph{high} if \(\Delta_i\ge1-\rho\), and \emph{middle} otherwise. A close source gives a low channel and a far source a high one. An intermediate source can give any of the three. The reader can find the class of each visible channel by computing \(\Delta_i\) and using the public value of \(L\).

Keep all labels independent and fair. At a low channel draw each observation from the mixture \((P_{i0}+P_{i1})/2\) independently of the label. The distance from either law to this mixture is \(\Delta_i/2\). Hence the joint law of the label and observation changes by \(\Delta_i/2\) in total variation.

At a high channel let \(g(y)\) be the label \(a\) maximizing \(P_{ia}(y)\), with ties settled in favor of zero. With a fair label the probability of an error is
\[
 \tfrac12\sum_y\min\{P_{i0}(y),P_{i1}(y)\}=(1-\Delta_i)/2.
\]
For each label \(a\), condition \(P_{ia}\) on \(g(y)=a\). Both conditioning events have positive probability, since the two error probabilities conditional on the respective labels sum to \(1-\Delta_i<1\). Conditioning deletes the mass of the error event and redistributes it over the retained outcomes. Its cost in total variation is precisely the deleted mass. Averaging over the two labels gives a cost of \((1-\Delta_i)/2\).

Leave middle channels unchanged. The \(qL\) label--observation pairs are independent, and each replacement costs at most \(\rho/2\). Changing one pair at a time and adding the distances bounds the distance between the two complete experiments by \(qL\rho/2=q\varepsilon\).

\emph{Comparing the ranks.}
In the modified experiment a visible high block is determined by its observations. Every unseen block and every visible low block is uniform. A visible middle block retains its original posterior. The posterior of the whole target is the product of these block laws. The circuit descriptions give a single algorithm for computing their rational probabilities, including the conditioning at high channels.

Fix an admissible \((A,D)\). A middle channel can come only from an intermediate source, so both views have the same set \(J\) of visible middle channels. They also have the same observations at those indices. Let \(E_J\) be the end rank of the realized blocks in their common posterior on \(J\), with \(E_J=1\) for \(J=\varnothing\).

Let \(H_A\) be the set of high channels visible in \(A\), and put \(m_A=L(q-|J|-|H_A|)\). Define \(H_D,m_D\) in the same way. For each outcome on \(J\), the fixed coordinates allow just one extension and the \(m_A\) fair bits allow \(2^{m_A}\) equally likely extensions. Lemma~\ref{lem:tier} gives
\[
 E_{V_A}(B)=2^{m_A}E_J,\qquad E_{V_D}(B)=2^{m_D}E_J.
\]
An intermediate source that gives a high channel is present in both views or in neither. Among the indices changing hands, exactly the far sources give high channels. Consequently
\[
 \log E_{V_A}(B)-\log E_{V_D}(B)
   =m_A-m_D=L(|H_D|-|H_A|)=Lh(A,D).
\]

\emph{Returning to program lengths.}
Apply Lemma~\ref{lem:tier} conditional on each view and average over its values. Take \(t=s+\lceil\log N\rceil+1\). Except with probability at most \(N2^{1-t}\le2^{-s}\), every name \(A\) satisfies
\[
 -t\le C(B\mid V_A)-\log E_{V_A}(B)\le c_0.
\]
Two numbers in this interval differ by at most its length, \(t+c_0\). This gives \eqref{eq:window} with \(c=c_0+1\) under the modified law. The event that \eqref{eq:window} holds for all admissible pairs depends only on the target and records for the fixed list. Returning to the original law therefore costs at most \(q\varepsilon\) once for the entire catalogue.
\end{proof}

\subsection{Matching bounds from the record names}

A name can make close records look revealing. If it spells part of a block before the reader receives the far record for that block, it can also make the reader underestimate a genuine gain.

\begin{proposition}[Names that spell target bits]\label{prop:names}
Suppose a catalogue containing the empty set has \(2^b\) distinct names encoding all words of length \(b\), where \(0\le b\le M\). One fixed decoder must recover the word, including its length, from \(q,L\) and its name. On any all-close source list, for each integer \(u\ge1\), with probability at least \(1-2^{-u}\) some name \(A\) satisfies
\begin{equation}\label{eq:names}
 \dd(\varnothing,A)\ge b-u-c_1 .
\end{equation}
For the full catalogue with \(q\ge2\), take the first \(q-1\) sources close and the last far. With probability at least \(1-2^{-u}-(q-1)\varepsilon\), some \(A\subseteq\{1,\ldots,q-1\}\) satisfies
\begin{equation}\label{eq:single-change}
 \dd(A,A\cup\{q\})\le L-\min(q-1,L)+u+c_2 .
\end{equation}
The constants can depend on the fixed decoders. The variation term in the second estimate vanishes if the transformed close outputs are independent of their labels.
\end{proposition}
\begin{proof}
For \eqref{eq:names} choose the name \(A\) spelling the first \(b\) bits of \(B\). A fixed interpreter reads those bits from \(q,L,A\) and appends the \(M-b\) remaining bits of its program. Thus \(C(B\mid V_A)\le M-b+O(1)\) on every draw.

The empty view is fixed. When \(u\le M\), fewer than \(2^{M-u}\) targets have a program shorter than \(M-u\) at that view. Since \(B\) is uniform, \(C(B\mid V_\varnothing)\ge M-u\) except with probability at most \(2^{-u}\). For \(u>M\) the inequality holds automatically. Subtracting gives \eqref{eq:names}, although \(h(\varnothing,A)=0\).

For \eqref{eq:single-change} let \(b=\min(q-1,L)\). Choose \(A\subseteq\{1,\ldots,b\}\) so that its membership bits spell the first \(b\) bits of the \emph{last block} \(B_q\). Again \(C(B\mid V_A)\le M-b+O(1)\). We need a lower bound at the larger view, whose name now depends on the target.

Replace all close observations by independent draws from their marginals at total cost at most \((q-1)\varepsilon\). The choice of \(A\) depends only on \(B_q\). The other \(M-L\) target bits are therefore still uniform given \(V_{A\cup\{q\}}\), even though this view contains the observations of \(B_q\). The conditional mass of any full target is at most \(2^{-(M-L)}\). Counting programs at each value of this view and averaging gives
\(C(B\mid V_{A\cup\{q\}})\ge M-L-u\)
except with probability at most \(2^{-u}\). Subtracting and returning to the original law proves \eqref{eq:single-change}.
\end{proof}

\begin{theorem}[Block-length thresholds]\label{thm:cardinality}
Let \(p=2L\), and fix \(0<\delta<1\). For all subsets of \([q]\), the worst-case threshold for direct estimation is \(2q+O_\delta(1)\). For the empty set together with all size-\(k\) subsets, \(1\le k<q\), it is
\[
 2\log\binom qk+O_\delta(1)
\]
uniformly in \(k\). The latter guarantee includes all admissible comparisons between two size-\(k\) views.
\end{theorem}
\begin{proof}
Put \(K=2^q\) for the full catalogue and \(K=\binom qk\) for the fixed-size catalogue. We have at most \(K+1\) names in either case. Choose \(s\) with \(2^{-s}<\delta/2\). If \(L\ge2\log K+c_\delta\), we can take \(c_\delta\) large enough that the right side of \eqref{eq:window} is strictly less than \(L/2\). Rounding then gives the right answer for every admissible comparison. Since \(K\ge q\) and \(L2^{-2L}\) decreases with \(L\), we have \(qL2^{-2L}/2<\delta/2\) throughout this range for all sufficiently large \(q\).

For the converse, take all sources close. In the full catalogue the membership bits of a name spell \(b=q\) bits. For the fixed-size catalogue take \(b=\lfloor\log K\rfloor\) and number the size-\(k\) sets lexicographically from zero. Write the first \(2^b\) numbers in binary, keeping leading zeros to make \(b\) bits. The decoder reads \(k\) from the size of the set and can then compute \(K\) and \(b\). One decoder works for all \(k\), and \(b\le M\) in both constructions.

Choose \(u\) with \(1-2^{-u}>\delta\). By \eqref{eq:names}, with probability greater than \(\delta\) one of the names saves at least \(\lfloor\log K\rfloor-u-c_1\) bits. Increasing \(c_\delta\) if necessary makes this strictly greater than \(L/2\) whenever \(L\le2\log K-c_\delta\). The correct count is zero, so rounding fails irrespective of the tie rule.
\end{proof}

For pairs of records the threshold is \(4\log q+O_\delta(1)\). The two endpoints excluded from the fixed-size result behave differently. At \(k=0\) only the empty view remains. At \(k=q\) there are two views, but the error \(q\varepsilon\) still counts all \(q\) channels. A constant block length suffices at fixed confidence in this case if we use the stronger public exponent \(p=2L+2\lceil\log(q+1)\rceil\). Indeed, \(q\varepsilon\le qL2^{-2L}/(2(q+1)^2)\). The proof of Theorem~\ref{thm:window} works with cutoff \(2^{-p}\) whenever \(p\) is a fixed computable function of \(q,L\). Its coding constant may depend on that function. Appendix~\ref{sec:general-bounds} treats a separately chosen exponent.

\subsection{The probability of a mistake above the threshold}

A name spelling about \(\log K\) bits accounts for only part of the saving needed when \(L/2\) is larger. On an all-close list, a few observations may happen to spell the rest. We now count the draws on which this happens.

\begin{proposition}[Failure above the threshold]\label{prop:tail}
Let \(p=2L\), and take \(K=2^q\) or \(K=\binom qk\) for the two catalogues of Theorem~\ref{thm:cardinality}. For all sufficiently large \(q\) and all integers \(L\ge2\log K\), the probability of any incorrect admissible comparison is \(O(K2^{-L/2})\), uniformly over lists and over \(1\le k<q\).

If each output includes an extra independent fair bit, the worst-case failure probability is \(\Theta(K2^{-L/2})\). The same rate holds without augmentation for the explicit polarization construction of Sahai and Vadhan \cite[Lemmas~3.3--3.5]{sv}. Here \(\Theta\) gives upper and lower bounds by positive constant multiples.
\end{proposition}
\begin{proof}
For the upper bound, take the largest positive integer \(s\) for which the right side of \eqref{eq:window} is strictly below \(L/2\). If such an \(s\) exists, then
\(s\ge L/2-\lceil\log(K+1)\rceil-c-1\),
so \(2^{-s}=O(K2^{-L/2})\). Otherwise \(L\) is within a constant of \(2\log K\) and the bound follows from probability at most one. The term \(qL2^{-2L}/2\) is also \(O(K2^{-L/2})\) since \(q\le K\).

For the lower bound, take all sources close and first suppose each output includes an extra independent fair bit. We need a nonempty view on every draw. In the fixed-size catalogue choose the name spelling the first \(b=\lfloor\log K\rfloor\) target bits. In the full catalogue always include index 1 and use membership of the other indices to spell the first \(b=q-1\) bits. In both cases \(2^b\ge K/2\).

Fix a positive integer \(g\), to be chosen below, and put \(a=\lfloor L/2\rfloor-b+g\). For all sufficiently large \(q\), we have \(1\le a\le L\) and \(a+b\le M\). Read the extra bits in the first \(a\) observations of the selected record of least index. Each target determines the name, so the chance of agreement with target bits \(b+1,\ldots,b+a\) is \(2^{-a}\) for every target. Thus \(B\) is still uniform given agreement. On at least three quarters of the agreements, \(C(B\mid V_\varnothing)\ge M-2\).

On agreement a program recovers \(b\) bits from the name, \(a\) from the observations and the rest from a literal suffix. It needs a fixed decoder and a description of \(g\) whose end the decoder can recognize, for instance the length of the binary expansion in unary followed by that expansion. These cost at most \(c_3+O(\log(g+2))\) bits. The saving on the draws just counted is at least
\[
 \lfloor L/2\rfloor+g-2-c_3-O(\log(g+2)).
\]
Choose \(g\) once so this exceeds \(L/2\). We have forced an error with probability at least \((3/4)2^{-a}\), a constant multiple of \(K2^{-L/2}\).

The argument only uses a bit that a fixed rule can read from each output and that is fair under either label on the chosen list. For the Sahai--Vadhan construction, let both source circuits at every index output a fresh fair bit. A direct product concatenates independent samples. A parity step first chooses a tuple of labels whose sum modulo two is prescribed, then outputs independent samples for those labels. If the two input laws are identical and uniform, every such label tuple gives the same uniform output law. Applying this observation to the parity, product and final parity steps shows that the first output coordinate is fair under either label. Fresh coins on different calls give the independent bits we need.
\end{proof}

\section{Counting one record at a time}\label{sec:readouts}

Suppose we want the net count for every pair of readers, but need not recover the saving in either reader's program. We can ask once, for each \(i\), whether record \(i\) alone saves more than half a block. This requires only the empty view and the \(q\) views with one record each.

Write \(\mathbf1\) for the indicator of a condition, equal to one when the condition holds and zero otherwise. On the same draw for all \(i\), form the labels \(z_i\) and the estimate \(\widehat h\) by
\[
 z_i=\mathbf1\{\dd(\varnothing,\{i\})>L/2\},\qquad
 \widehat h(A,D)=\sum_{i\in D\setminus A} z_i-\sum_{i\in A\setminus D}z_i .
\]
If every far source receives label one and every close source label zero, then \(\widehat h=h\) for every admissible pair. Intermediate indices occur in neither sum for such a pair. Conversely, an incorrect label at a promised index already gives a wrong count for the empty view against that singleton. The actual saving between arbitrary views remains \(\dd(A,D)\).

\begin{theorem}[Direct and singleton estimates]\label{th:scale}
Let \(q\) tend to infinity, with \(p=2L\).
\begin{enumerate}
\item If \(L/q\to c\) for a finite \(c>2\), direct estimation succeeds on the full catalogue with probability \(1-2^{-\Omega(q)}\), uniformly over lists. If \(L/q\to c\) with \(0<c<2\), some fully promised lists have, with probability \(1-2^{-\Omega(q)}\), an incorrect direct comparison between two views differing by just one record.
\item The worst-case fixed-confidence threshold for \(\widehat h\) on the full catalogue is \(2\log q+O_\delta(1)\). If \(L/\log q\to c\) for a finite \(c>2\), then \(\widehat h=h\) on every admissible pair with probability \(1-q^{-\Omega(1)}\), uniformly over lists. If \(L/\log q\to c\) with \(0<c<2\), some all-close lists have a wrong singleton label with probability \(1-q^{-\Omega(1)}\).
\end{enumerate}
The failure bounds \(2^{-\Omega(q)}\) and \(q^{-\Omega(1)}\) mean at most \(2^{-\alpha q}\) and \(q^{-\alpha}\), respectively, for some constant \(\alpha>0\) and all sufficiently large \(q\).
\end{theorem}
\begin{proof}
\emph{Direct comparisons.}
Suppose \(L/q\to c>2\). Choose \(0<\beta<c/2-1\) and apply Theorem~\ref{thm:window} with \(N=2^q\) and \(s=\lfloor\beta q\rfloor\). After division by \(q\) the error bound tends to \(1+\beta\), whereas \(L/(2q)\) tends to \(c/2>1+\beta\). Thus the error is eventually less than \(L/2\). Both \(2^{-s}\) and \(q\varepsilon\) are exponentially small in \(q\).

If \(0<c<2\), use the list from \eqref{eq:single-change}, with only the last source far. Choose \(0<\beta<\min(1,c)-c/2\) and put \(u=\lfloor\beta q\rfloor\). The upper bound on the saving, divided by \(q\), tends to
\(c-\min(1,c)+\beta<c/2\).
Adding the last record thus saves less than half a block for some reader, although the count increases by one. The exceptional probability \(2^{-u}+(q-1)\varepsilon\) is exponentially small since \(L/q\to c>0\).

\emph{Singleton labels.}
For fixed confidence the catalogue of \(q+1\) views is the case \(k=1\) of Theorem~\ref{thm:cardinality}. Its upper bound gives a strict half-block margin at every promised singleton. For the lower bound, the first \(2^{\lfloor\log q\rfloor}\) singleton names can spell any \(\lfloor\log q\rfloor\)-bit prefix. On an all-close list, \eqref{eq:names} gives a saving strictly above \(L/2\) for some singleton with probability greater than \(\delta\) whenever \(L\le 2\log q-c_\delta\) for a sufficiently large constant \(c_\delta\). The strict inequalities matter because \(z_i\) assigns zero at a tie.

For \(L/\log q\to c>2\), choose \(0<\beta<c/2-1\) and \(s=\lfloor\beta\log q\rfloor\). Theorem~\ref{thm:window} gives the strict margin except with probability at most
\(2^{-s}+qL2^{-2L}/2=q^{-\Omega(1)}\).
For \(0<c<2\), choose \(0<\beta<1-c/2\) and \(u=\lfloor\beta\log q\rfloor\). The same singleton names now give a saving of at least \(\lfloor\log q\rfloor-u-c_1>L/2\) for large \(q\), except with probability at most \(2^{-u}=q^{-\Omega(1)}\).
\end{proof}

For \(L\ge2\log q\), the worst-case probability that \(\widehat h\) fails is \(\Theta(q2^{-L/2})\) under either implementation in Proposition~\ref{prop:tail} that supplies a fair bit. Indeed, its upper bound controls the strict margin at all \(q+1\) views. Its lower-bound event for \(k=1\) makes the strict test itself give a false positive.

In the next section we need two guarantees on the same draw. The comparisons should be correct and the target should have no short description even without auxiliary input. We call a failure probability \emph{negligible} in input length \(n\) if it is eventually smaller than \(n^{-a}\) for every fixed \(a>0\). For polynomially many records, take \(s=u=\lceil\log(n+2)\rceil^2\) and choose \(L\) large enough for strict rounding and for \(qL2^{-2L}/2\le2^{-s}\). Since \(B\) is uniform on \(M\) bits, counting programs shorter than \(M-u\) gives
\(\Pr\{C(B)<M-u\}\le2^{-u}\).
Adding this to the comparison failure bound still gives negligible failure.

\section{Decision problems expressed by a comparison}\label{sec:decision}

Which decision problems can we express by requiring that on almost every draw the saving fall on a prescribed side of a threshold?

A \emph{promise problem} specifies disjoint YES and NO sets. An algorithm must be correct on their union, the promise. We call the problem \emph{decidable} if each set is decidable. A \emph{many-one reduction} maps an input to one query, taking YES to YES and NO to NO. A problem is \emph{complete} for a class if it belongs to the class and every problem in the class reduces to it. We use deterministic polynomial-time reductions.

Write \(\SZK\) for the class of promise problems with statistical zero-knowledge proofs. In such a proof a prover interacts with a probabilistic polynomial-time verifier. On YES inputs an honest prover can convince the verifier with high probability. On NO inputs every prover has bounded acceptance probability, separated from the YES guarantee. The zero-knowledge condition asks that on YES inputs an efficient simulator, given the input, reproduce the verifier's view up to negligible total variation distance. Requiring this for the honest verifier gives the same class as requiring it for arbitrary probabilistic polynomial-time verifiers \cite[Theorem~2 and footnote~1]{gsv}.

\subsection{The test and its confidence requirement}

One polynomial-time procedure specifies, on each input \(x\) of length \(n\), a joint sampler, a list of tests and a Boolean circuit that combines their answers. The sampler uses polynomially many fair bits to produce an exactly uniform \(M\)-bit target \(B\) and polynomially many records. We now allow the records to be dependent. A view supplies the public dimensions and the selected records with their indices. The sampler may use all of \(x\), whereas a program describing \(B\) receives only its named view as auxiliary input. The dimensions, view names and integer thresholds are computable in polynomial time from \(x\) before sampling. We require \(M\ge n\) for all sufficiently large \(n\).

A test compares two views \(U,V\) of the same draw. Set
\[
 d=\lceil\log(M+2)\rceil^2,\qquad D=C(B\mid U)-C(B\mid V).
\]
The test specifies the views and a threshold \(\theta\in\mathbb Z\) with \(|\theta|\le M\). It answers one for a small saving and zero for a large saving. Both answers also require the target to have unconditional complexity at least \(M-d\). Use one tolerance \(0\le\eta(n)<1/2\) for every test on every input of length \(n\). The answer is
\[
\begin{array}{cll}
 1 &\text{if}& \Pr\{C(B)\ge M-d,\ D\le\theta-d\}\ge1-\eta(n),\\[2pt]
 0 &\text{if}& \Pr\{C(B)\ge M-d,\ D\ge\theta+d\}\ge1-\eta(n),\\[2pt]
 * &\text{otherwise}.&
\end{array}
\]
The events in the first two lines are disjoint. At most one can have probability greater than one half. An answer is a property of the sampler on \(x\). The procedure specifies the test without computing this property.

A \emph{truth-table reduction} prepares all its queries before receiving any answers, then combines the answers by a Boolean circuit. A query outside the destination promise has value \(*\), meaning undetermined. We use the same rule for combining query answers and test answers \cite[Definition~19 and preceding discussion, conference version]{aht}. Evaluate each gate in turn. A zero forces an AND gate to zero and a one forces an OR gate to one. Otherwise an AND or OR gate with an unknown input returns \(*\). NOT sends \(*\) to \(*\), and gates on definite bits act as usual. Thus a definite output survives replacing any number of stars by definite bits, as one sees by following the gates in order.

We say the scheme \emph{represents} the source problem if there is a negligible common tolerance \(\eta\) as above for which the circuit returns one on every YES input and zero on every NO input.

\begin{theorem}\label{th:class}
A decidable promise problem belongs to \(\SZK\) if and only if a scheme represents it by the answer to one test. It is deterministic polynomial-time truth-table reducible to a problem in \(\SZK\) if and only if a scheme represents it by a polynomial-size circuit on polynomially many tests. The compared views may overlap arbitrarily.
\end{theorem}
\begin{proof}
\emph{From queries to tests.}
The promise problem Statistical Difference asks whether the laws of two sampling circuits are far or close. Sahai and Vadhan give completeness for \(\SZK\) with far pairs as YES instances. Since \(\SZK\) is closed under interchanging YES and NO, we may use the opposite convention, with close pairs as YES instances \cite[Theorem~3.1 and Corollary~4.4]{sv}.

Reduce each query to a pair in this convention and use all \(q\) pairs in one draw as in Section~\ref{sec:model}. Add a dummy pair if there are no queries. For query \(i\) use \(U=V_\varnothing\), \(V=V_{\{i\}}\) and \(\theta=\lfloor L/2\rfloor\). The predicted saving is zero on a close pair and \(L\) on a far pair. We need the comparison error and the extra margin \(d\) to fit in half a block.

Take \(L=(n+n_0)^2\), \(p=2L\) and \(s=\lceil\log(n+2)\rceil^2\), with \(n_0\) a sufficiently large fixed integer. The number \(q\) is polynomially bounded, so \(M=qL\) is polynomial in \(n\) and for all sufficiently large \(n\),
\[
 \lceil\log(q+1)\rceil+s+c+d+1<L/2.
\]
The extra bit allows for rounding \(\theta\) down. By Theorem~\ref{thm:window} and the unconditional count in Section~\ref{sec:readouts}, all promised queries meet their respective tests on the same draw except with probability at most
\(2^{-s}+q\varepsilon+2^{-d}\).
This bound is negligible uniformly in \(x\). For a common tolerance at each length, use a polynomial upper bound on \(q\) and the lower bound \(\lceil\log(L+2)\rceil^2\) on \(d\) in the failure probability. At the finitely many smaller lengths, increase \(s\) and then \(L\) as needed to satisfy the margin and make the bound strictly less than \(1/2\).

Each promised query therefore receives the correct definite answer. A query outside the promise either keeps its star or acquires a definite answer. In either case a definite circuit output survives. Starting with one many-one query gives the single-test assertion.

\emph{From tests to entropy comparisons.}
We first compare averages on inputs with short descriptions. Decidability will let us pass to all inputs.

For a finite random variable \(X\), the \emph{entropy} \(H(X)\) is the average of \(-\log\Pr(X=z)\) over outcomes \(z\), measured in bits. Thus
\[ H(X)=-\sum_z\Pr(X=z)\log\Pr(X=z),\]
where the sum runs over positive masses. The \emph{conditional entropy} \(H(X\mid W)\) averages the entropy of the conditional law given \(W=w\) over the values \(w\).

Vadhan used the conditional entropy of a fair bit given a sample from the circuit it selects to characterize \(\SZK\) \cite[Proposition~3.2]{vadhan}. Here we need two conditional entropies for the same target. Fix an input and a test, and put \(J=H(B\mid U)-H(B\mid V)\). For either view \(W\) we claim that
\begin{equation}\label{eq:expected}
 H(B\mid W)-O(\log(M+2))\le\mathbb E C(B\mid W)
 \le H(B\mid W)+C(x)+O(\log(n+2)).
\end{equation}
For the lower bound fix \(W=w\) and choose one shortest program for each possible target. At this view the program determines the target and our choice makes the target determine the program. They have the same entropy. A literal description bounds the number of possible program lengths by \(M+O(1)\). The entropy of the length is therefore \(O(\log(M+2))\). Conditional on length \(j\), there are at most \(2^j\) programs, giving at most \(j\) further bits of entropy. Adding these bounds and averaging over \(w\) gives the left inequality.

For the upper bound include a shortest program for \(x\), its length, the test index and the choice of view. Apart from the program for \(x\) these fields take \(O(\log(n+2))\) bits, since \(C(x)\le n+O(1)\) and the list of tests has polynomial size. From \(x,w\) and this index information, a fixed decoder can enumerate the sampler tapes and compute the conditional law. A Shannon code assigns each supported \(b\) a binary word of length
\(\lceil-\log\Pr(B=b\mid W=w)\rceil\)
so that no word begins with another. Indeed, for these lengths \(\ell_b\) we have \(\sum_b 2^{-\ell_b}\le1\). Assign words in order of increasing length. Each earlier word of length \(j\) rules out just \(2^{\ell_b-j}\) words of length \(\ell_b\), so at least one remains when we reach \(b\). Its expected length exceeds the conditional entropy by at most one bit. This proves the other inequality in \eqref{eq:expected}.

Both expectations in \eqref{eq:expected} differ from their respective entropies by amounts in the same interval. Since \(M\) is polynomial in \(n\), subtracting gives
\[
 |\mathbb E D-J|\le C(x)+O(\log(n+2))
\]
uniformly in the test index. Also \(|D|\le M+O(1)\) by literal coding. For answer one, separate the event \(D\le\theta-d\) from the exceptional draws to obtain
\[
 \mathbb E D\le\theta-d+\eta(n)(2M+d+O(1)).
\]
For answer zero the corresponding lower bound is
\(\mathbb E D\ge\theta+d-\eta(n)(2M+d+O(1))\).
The terms multiplied by \(\eta(n)\) contribute \(o(1)\). Along any sequence with \(C(x)=O(\log(n+2))\), the margin \(d\) dominates the remaining logarithmic error because \(M\ge n\) eventually. For large \(n\), answer one then implies \(J\le\theta-d/2\) and answer zero implies \(J\ge\theta+d/2\).

\emph{Why short descriptions suffice.}
For a general input the term \(C(x)\) may be much larger than \(d\). Instead of trying to bound it on every input, we adapt the argument of Allender, Hirahara and Tirumala \cite[proofs of Theorems~15 and~28, conference version]{aht}. At each length where this substitution fails, the first failure has a short description.

Fix an algorithm that enumerates the sampler tapes and computes a rational approximation \(j'\) to each \(J\) within \(1/10\). Use the provisional answer one for \(j'\le\theta-3\), zero for \(j'\ge\theta+3\) and \(*\) otherwise. The circuit on these provisional answers is computable, with no time bound.

Suppose it gives a wrong or undetermined output on a promised input at infinitely many lengths. Given any such length \(n\), search the strings of length \(n\) in lexicographic order. Use the two source deciders to find the promised inputs and their required answers, and the rational tests to find the first failure. This search never asks for a shortest program or for the value of \(\eta\). Describing \(n\) and the fixed search describes the input it finds in \(O(\log(n+2))\) bits. For all sufficiently large such lengths, \(d/2>3+1/10\), so the preceding bounds preserve every definite test answer on this input. Replacing stars cannot spoil the correct circuit output. This contradicts the choice of the input.

\emph{Implementing the reduction.}
Only the correctness argument needs to enumerate random tapes. To construct the queries in polynomial time, write \(\otimes\) for independent draws of two factors and use parentheses for a pair obtained from one joint draw. Build sampling circuits for
\[
 P=(B,U)\otimes V,\qquad Q=U\otimes(B,V).
\]
Entropy adds on independent factors, and the chain rule writes the entropy of a pair as the entropy of one variable plus the conditional entropy of the other. Hence
\[
 H(P)-H(Q)=H(B,U)+H(V)-H(U)-H(B,V)=J.
\]
This identity holds even if the two views share records.

Goldreich and Vadhan established completeness of Entropy Difference using strict gaps greater than one bit in either direction \cite[Definition~1.2 and Theorems~1.3--1.4]{gv}. We use the equivalent \(\SZK\)-complete formulation in \cite[Theorem~3.1]{vadhan}. For circuits \(P_1,P_2\) the YES condition is \(H(P_1)-H(P_2)\ge1\), and the NO condition is \(H(P_1)-H(P_2)\le-1\).

Let \(\U_j\) denote an independent uniform \(j\)-bit string, empty for \(j=0\). Query \((Q\otimes\U_\theta,P)\) if \(\theta\ge0\) and \((Q,P\otimes\U_{-\theta})\) otherwise. Both queries have ordered entropy difference \(\theta-J\). A definite provisional answer puts this difference at least \(3-1/10\) above or below zero, with positive sign for one. Thus either convention preserves the answer. We may pad the outputs with fixed bits to equalize lengths. The bound \(|\theta|\le M\) keeps the circuits polynomial in size.

A finite table handles the exceptional lengths, using fixed YES or NO queries there. For one test the result is a many-one reduction to Entropy Difference. For several tests we keep the original gates and obtain a truth-table reduction.
\end{proof}

\section{The width of an indispensable record}\label{sec:width}

Suppose that a reader with all the records can describe the target in a few bits. If withholding any one record leaves the target uniform, how many bits must each record contain? The \emph{width} of a record counts its public bits. The block length in our earlier bounds counted private bits of the target.

Let \(B\) be uniform on \(m\ge1\) bits and put \(d=\lceil\log(m+2)\rceil^2\). Let \(W=(W_1,\ldots,W_r)\) be an ordered tuple of \(r\ge1\) records, and write \(W_{-i}\) for the tuple with record \(i\) omitted. The lower bound concerns one index \(i\). The converse meets it to within a constant at every index.

\begin{theorem}[Width needed for a short joint description]\label{th:width}
If \(B\) is independent of \(W_{-i}\) and \(\Pr\{C(B\mid W)\le d\}\ge1/2\), then the fixed width of \(W_i\) is at least \(m-d-1\).

Conversely, fix a decidable problem in \(\SZK\) and any polynomially bounded integer \(h=h(x)\ge1\) computable in polynomial time. There is a polynomial-time sampler with \(m=\max(|x|,m_0)\) for a fixed constant \(m_0\), and polynomially many records of width \(m-d+O(1)\) each. On every input each proper subtuple is independent of \(B\), and every subtuple of size at most \(h\) consists of mutually independent uniform words. With negligible failure in \(|x|\), the sampler satisfies
\[
\begin{array}{lll}
 \text{YES:} & C(B)\ge m-d, & C(B\mid W)\ge m-d,\\
 \text{NO:}  & C(B)\ge m-d, & C(B\mid W)\le d .
\end{array}
\]
\end{theorem}
\begin{proof}
\emph{Counting the possible completions.}
Suppose \(W_i\) has width \(\ell\). Fix a value of \(W_{-i}\) of positive probability. For each of the \(2^\ell\) possible missing words, list the targets printed at the completed tuple by programs of length at most \(d\). Each list contains at most \(2^{d+1}-1\) targets. Whenever the conditional description is short, \(B\) belongs to the union of these lists, even if the choice of the missing word depends on \(B\).

By independence, \(B\) is still uniform at the given value of \(W_{-i}\). Thus
\[
 \Pr\{C(B\mid W)\le d\mid W_{-i}\}\le 2^{\ell-m}(2^{d+1}-1).
\]
If \(\ell\le m-d-2\), the right side is strictly less than \(1/2\). Averaging over \(W_{-i}\) would contradict the hypothesis.

\emph{How much of the target to store.}
Reserve \(g\) bits for a fixed decoder and leave \(d-g\) bits of the target for the program to give literally. The records must then account for a prefix of length \(a=m-d+g\). We choose the constant \(g\) once the decoder is specified, then take \(m_0\) large enough that \(1\le a\le m\) whenever \(m\ge m_0\).

We add a uniform \(a\)-bit word \(S\) to the prefix coordinate by coordinate modulo two, an operation denoted by \(\oplus\). The full tuple will give the reader this sum and observations that reveal \(S\) on NO inputs and are almost independent of \(S\) on YES inputs.

\emph{Sampling the observations.}
Reduce \(x\) to a Statistical Difference pair with close pairs as YES instances, as in Theorem~\ref{th:class}. Polarize with exponent \(2m\). Draw \(S\) uniformly and use each of its \(a\) bits in turn as the label for an independent channel call. Encode the two transformed circuit descriptions and the \(a\) outputs as a tuple \(T\), with a length header so that it can be read even after padding. Its length \(\tau\) is fixed for the given \(x\).

On YES inputs the law of \((S,T)\) is within \(a2^{-2m}/2\) in total variation of the product of its marginals. On NO inputs choosing the more likely label at each observation recovers \(S\) except with probability at most \(a2^{-2m}/2\). Both bounds follow by summing the one-bit estimates in the proof of Theorem~\ref{thm:window} over the \(a\) calls.

\emph{Distributing the sum and the observations.}
Draw \(B=B_0B_1\) independently of \((S,T)\), with \(|B_0|=a\). Let \(v\) be the least power of two at least \(\max(2,h+1,\tau)\). Arrange \(r=v^2\) records in \(v\) consecutive groups of \(v\) records each. Every record contains an \(a\)-bit word and one additional bit.

Choose the first \(r-1\) words independently and uniformly. Choose the last to make the sum of all \(r\) words under \(\oplus\) equal to \(B_0\oplus S\). For the additional bits, pad \(T\) with zeros to \(v\) bits. In group \(j\) choose the \(v\) additional bits uniformly subject to their parity, the sum modulo two, being the \(j\)-th padded bit of \(T\). Use \(v-1\) fresh fair bits per group and set the last bit to give the required parity. Since \(h,\tau\) are polynomially bounded, so are \(v,r\), the output length and the sampling time.

\emph{A reader missing at least one record.}
Fix \(B,S,T\) and all the additional bits. For any proper subset of the \(a\)-bit words, each assignment to the visible words has the same number of completions. All but one of the missing words are free and the prescribed sum determines the last. The visible words are therefore uniform under this conditioning. The additional bits depend only on \(T\) and fresh randomness, both independent of \(B\). It follows that every proper subtuple is exactly independent of \(B\), even on inputs outside the promise.

A reader with at most \(h<v\) records also misses an additional bit in every group. In each group every visible assignment has equally many completions to either parity. Conditional on \(T\), these visible bits are jointly uniform across the groups. Together with the preceding count for the words, this proves that the reader sees mutually independent uniform records.

\emph{A reader with all the records.}
The number of records gives \(v\), the group parities give \(T\), and the sum of the words gives \(B_0\oplus S\). On NO inputs a fixed decoder recovers \(S\) by choosing the most likely labels, obtains \(B_0\) by addition and appends its literal payload \(B_1\). The decoder needs neither \(g\) nor \(m_0\). Taking \(g\) at least its constant overhead gives length at most \((d-g)+g=d\) whenever the labels are correct.

On YES inputs replace \(S\) by a fresh uniform word independent of \(T\) before forming the records. Under this law \(B_0\oplus S\) is uniform even given \(B,T\). The whole tuple is consequently independent of \(B\). Counting short programs at each tuple value gives
\(\Pr\{C(B\mid W)<m-d\}\le2^{-d}\)
under the modified law. Returning to the original law costs at most \(a2^{-2m}/2\).

The unconditional bound costs another \(2^{-d}\) on either side. Joint failure is at most \(2\cdot2^{-d}+a2^{-2m}/2\) on YES and \(2^{-d}+a2^{-2m}/2\) on NO, both negligible in \(|x|\). The width is \(a+1=m-d+g+1\).
\end{proof}

In secret sharing one specifies which sets of readers may reconstruct a secret from their shares. Vaikuntanathan and Vasudevan study families of such sets associated with a language, asking when the shares can be generated efficiently even if reconstruction takes unbounded time \cite[Definition~2.9 and Theorem~3.1, full version]{vv}. Here only the full tuple can carry information about \(B\). The input controls how short a description that tuple permits. Each bit we leave for the program to supply saves a bit in every record, up to the constant cost of the decoder and the additional bit.

\section{Questions left by the bounds}\label{sec:open}

In Proposition~\ref{prop:tail} the name supplies about \(\log K\) target bits. Once half a block is longer than this prefix, the construction needs a further coincidence. We obtained one by reading a fair bit from each observation on a particular all-close list. For a prescribed family of output laws, what weaker conditions suffice for the same order of failure probability?

Theorem~\ref{th:width} uses a growing number of records to distribute the circuit descriptions and observations. Can we obtain the same high and low conditional complexities with just one public record if the record and the target must both be uniform strings of the same length? In particular, can we do so for every decidable problem in noninteractive statistical zero knowledge, where prover and verifier share a random string and the prover sends one message?

\appendix
\section{Bounds for a separately chosen polarization exponent}\label{sec:general-bounds}

In Section~\ref{sec:threshold} the reader uses \(q,L\) to recover the cutoff for classifying the transformed channels. Now let \(p\ge2\) be an arbitrary integer that need not be recoverable from the view. The visible circuits still determine the posterior under the original law. We can therefore work directly with the probability it assigns to the realized target. As before, \(M=qL\) and \(\varepsilon=L2^{-p}/2\).

\begin{theorem}[Differences and the unconditional length]\label{th:overlap}
Fix a catalogue of \(N\ge1\) views. There are nonnegative integer constants \(c_4,c_5\) depending only on the description conventions such that, for any integers \(s,u\ge1\), with probability at least \(1-2^{-s}-4q^2\varepsilon-2^{-u}\), both \(C(B)\ge M-u\) and
\[
 |\dd(A,D)-Lh(A,D)|\le s+\lceil\log(N(M+c_4+1))\rceil+c_5
\]
hold for all admissible pairs. For the difference bound alone the term \(2^{-u}\) can be dropped.
\end{theorem}
\begin{proof}
\emph{The contribution of one record.}
Write \(\Pr(B\mid V_A)\) for the conditional mass at the realized target and use the same convention for a block and its record. Put
\[
 S_A=-\log\Pr(B\mid V_A),\qquad
 I_i=\log(2^L\Pr(B_i\mid T_i)).
\]
Thus \(I_i\) measures the change in log probability of the realized block from its initial mass \(2^{-L}\). The block experiments are independent, so
\[
 S_A=M-\sum_{i\in A} I_i.
\]
For a possible observation \(y\), the posterior probability of label \(a\in\{0,1\}\) is
\(P_{ia}(y)/(P_{i0}(y)+P_{i1}(y))\).
The reader can compute these fractions from the visible circuits alone and multiply them to obtain the block probabilities.

We will allow an error of \(\gamma=1/q\) in \(I_i\) at each promised index. For a close source let \(P\) be the joint law of the block and record and \(Q\) the product of their marginals. The low-channel replacement in Section~\ref{sec:threshold}, now using \(\Delta_i\le2^{-p}\), gives \(\TV(P,Q)\le\varepsilon\). At every outcome of positive \(P\)-mass the ratio \(P/Q\) equals \(2^{I_i}\). Hence
\[
 \begin{array}{lll}
 I_i>\gamma &\Longrightarrow& P-Q\ge(1-2^{-\gamma})P,\\
 I_i<-\gamma&\Longrightarrow& Q-P\ge(2^\gamma-1)P .
 \end{array}
\]
For \(0<\gamma\le1\), both multipliers are at least \(\gamma/2\). Indeed \(1-2^{-\gamma}\) is concave and lies above the chord from 0 to 1, and \(2^\gamma-1\ge1-2^{-\gamma}\). Each of the positive and negative parts of \(P-Q\) has total mass \(\TV(P,Q)\). Summing the two estimates gives \(\Pr(|I_i|>\gamma)\le4q\varepsilon\).

For a far source, choosing the more likely label at each observation gives a block of largest posterior mass, say \(w^*\). Its conditional error probability is \(1-w^*\), so \(\mathbb E(1-w^*)\le\varepsilon\). When the decoder is correct and \(w^*\ge2^{-\gamma}\), the realized block satisfies \(L-\gamma\le I_i\le L\). The chance that either condition fails is at most
\[
 \varepsilon+\frac{\varepsilon}{1-2^{-\gamma}}\le3q\varepsilon ,
\]
by the decoding bound and Markov's inequality applied to \(1-w^*\).

A union bound over the promised indices costs at most \(4q^2\varepsilon\). In \(S_A-S_D\) every shared term cancels, including those for intermediate records. For an admissible comparison at most \(q\) promised terms remain. On the event just obtained we therefore have, simultaneously,
\[
 |S_A-S_D-Lh(A,D)|\le q\gamma=1.
\]

\emph{From conditional mass to program length.}
A literal program gives \(C(b\mid v)\le M+c_4\) for every target \(b\) and view value \(v\). Fix \(v\). At most \(2^j\) targets have shortest program length \(j\), and each one satisfying
\(j<-\log\Pr(b\mid v)-t\)
has conditional mass less than \(2^{-j-t}\). Thus each possible length contributes at most \(2^{-t}\) to the probability of this event. Summing over lengths gives the bound \((M+c_4+1)2^{-t}\).

In the other direction the decoder computes the posterior and constructs the Shannon code used in \eqref{eq:expected}. Here the view itself suffices to compute the distribution. Rational comparisons with powers of two give the lengths \(\lceil-\log\Pr(b\mid v)\rceil\) exactly. Assigning words in a fixed order, breaking ties lexicographically, gives
\(C(b\mid v)\le-\log\Pr(b\mid v)+O(1)\)
on the support.

Take \(t=s+\lceil\log(N(M+c_4+1))\rceil\). Averaging over view values and then summing over names puts every \(C(B\mid V_A)-S_A\) in the same interval \([-t,O(1)]\) except with probability at most \(2^{-s}\). The length of this interval plus the one bit allowed above gives the stated difference bound. Counting short programs for the uniform target gives \(C(B)\ge M-u\) at the additional cost \(2^{-u}\).
\end{proof}

If every visible source is promised, the reader can identify the far ones without knowing \(p\). We can then bound the description length itself by counting the bits outside the corresponding blocks.

\begin{lemma}[Length at a promised view]\label{lem:flat}
Fix a catalogue of \(N\ge1\) views, write \(R_A=M-Lf(A)\), and let \(s\ge1\) be an integer. With probability at least \(1-2^{-s}-q\varepsilon\), every view whose visible sources are all promised satisfies
\[
 R_A-s-\lceil\log N\rceil\le C(B\mid V_A)\le R_A+c_6 ,
\]
for a constant \(c_6\) independent of \(p,q,L\) and the catalogue.
\end{lemma}
\begin{proof}
Replace every close record by a draw from its marginal law independent of its block. At a view containing only promised sources, the \(R_A\) target bits outside the visible far blocks are uniform even given the view and the values of those far blocks. Each full target thus has conditional probability at most \(2^{-R_A}\). Take \(t=s+\lceil\log N\rceil\). There are fewer than \(2^{R_A-t}\) programs shorter than \(R_A-t\) when the cutoff is positive, and none otherwise. The lower bound fails with probability at most \(2^{-t}\) per name and at most \(2^{-s}\) over the catalogue.

For the upper bound work under the original law. A decoder computes \(\Delta_i\) at each visible index. For \(p\ge2\) a close source has \(\Delta_i\le1/4\) and a far source has \(\Delta_i\ge3/4\). The cutoff \(1/2\) therefore suffices. The decoder uses the most likely labels in the visible far blocks and reads the other \(R_A\) bits literally from the program. Its fixed overhead is \(c_6\).

Returning the lower bound to the original law costs at most \(\varepsilon\) per close block. For the upper bound it suffices that all far blocks decode correctly, at a cost of at most \(\varepsilon\) per far block. We count each block only once across the catalogue, giving the total \(q\varepsilon\).
\end{proof}

\end{document}